\documentclass[11pt]{article}
\usepackage[letterpaper,left=1.09in,right=1.09in,top=1.06in,bottom=1.04in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{RGB}{21,46,74}
\definecolor{teal}{RGB}{0,98,97}
\definecolor{wash}{RGB}{236,244,246}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal]{hyperref}
\hypersetup{pdftitle={The price of an early inverse},pdfauthor={Jaden Wong}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\ceilog}[1]{\ceil{\log_2 #1}}

\newcommand{\mass}{\mathcal K}

\newcommand{\headline}[1]{\medskip\noindent{\color{teal}\bfseries #1.}\enspace}

\begin{document}
\thispagestyle{plain}
\noindent{\color{teal}\small\scshape Algorithms \enspace / \enspace Arithmetic circuits}\par
\vspace{1.1em}
\noindent{\color{ink}\huge\bfseries The price of an early inverse\par}
\vspace{.45em}
\noindent{\Large Work and deadlines in simultaneous modular inversion\par}
\vspace{.8em}
\noindent Contributed by Jaden Wong \hfill 22 December 2026\par
\vspace{.5em}
{\color{teal}\hrule height .9pt}
\begin{abstract}
How many multiplications are needed when the inverses of a batch of units have different deadlines? We study product circuits with free reuse of ordinary products, broadcast of the shared inverse, and fanout at most two for each subsequent inverse-dependent product. For $n\ge2$ and positive integral depth budgets $d_i$, we prove that the exact minimum is
$3n-5+\max\{2,\lceil\sum_i2^{1-d_i}\rceil\}$.
The proof cuts the inversion wire, applies a complement-circuit bound of He, Cai and Zhou, and packs binary trees into the available branches. For a common budget we determine the least elapsed time at that work, including the cost of preparing the complementary products. In particular a single final layer costs exactly $4n-5$ multiplications even without a fanout restriction. When inversion takes one round, a recursive schedule on $n=2^h$ inputs attains the earliest finish in $h+2$ rounds with $O(n(1+\log h))$ multiplications. At minimum work we also give a four-test algorithm for heterogeneous input arrivals and output tails. We distinguish structural depth from elapsed time throughout.
\end{abstract}

\section{How expensive is the last layer?}
Consider sixteen independent units modulo the same integer. A binary product tree can reduce them to one product in four rounds. Once its inverse returns, the familiar downward traversal takes four more rounds. The multiplication bill is $45$. A different strategy prepares all sixteen products with one factor missing. The last round now consists of sixteen independent multiplications. How many multiplications are actually necessary to obtain this shorter return path?

For the model defined below, the answer is $59$. The saving over a direct construction of the complementary products arises from sharing computations between \emph{different} missing factors. The extra cost over $45$ pays for branching from one inverse into sixteen ready answers. Between these endpoints the minimum work values are $51$ for two return layers and $47$ for three. These numbers assume a single inversion in every case.

\headline{What the comparison means}
The relevant resource is the number of modular multiplications in an algebraic circuit. A multiplication takes one round, and independent multiplications may execute together. Inversion is an existing operation with prescribed duration. The model describes a dependency graph without a limit on the number of processors. It makes no prediction of clock speed on a particular machine.

\headline{Three questions}
First, if each output $i$ has a bound $d_i$ on its distance from the inverse, how many multiplications are forced? Second, if the inversion takes only a few rounds, will the other factors be ready in time? Third, if inputs are released at different times and outputs have different amounts of subsequent work, which tree should one use at the lowest possible multiplication count? The answers use, respectively, a packing argument, a rigidity argument, and a pair of minimax problems on a common tree.

\subsection{Relation to earlier work}
Montgomery's simultaneous inversion method \cite{mont,flint} uses one inversion and $3(n-1)$ multiplications. Replacing a serial sequence by an arbitrary binary reduction tree preserves this count. Visegr\'ady \cite{vise} gives parallel schedules in which products omitting a single input are prepared while the aggregate product or its inverse is computed. A single final layer is therefore an established objective and construction. Our first question concerns its price and the price of intermediate deadlines.

He, Cai and Zhou \cite{hcz} study the computation of all messages omitting one input in a binary circuit. Their sharp work bound, their characterization of equality by unrooted trees, and their diameter theorem are the principal ingredients from prior work. Their latency is measured on the entire message circuit. Here a specific output is fed through an inverter to a specific input. The multiplicative depth from that input alone has a different cost. The distinction matters even when all other inputs arrive at once. We use only their proved structural results. Their separate conjecture on optimal work at a prescribed whole-circuit latency has a reported counterexample at $(13,4)$ \cite{counter}.

Binary codes give the capacity constraint used below. We use Kraft's inequality \cite{kraft} and the minimax tree interpretation discussed by Gawrychowski and Gagie \cite{minimax}. An individual minimax problem accounts for a single vector of offsets. At minimum work, the same tree has to serve two such vectors. We will see an exact loss of up to two layers from this coupling.

\headline{Scope of the results}
The claims are restricted to circuits with the distinguished product and formal identities specified in Section~\ref{sec:model}. The paper does not address the cost of obtaining a single inverse, special identities of a particular modulus, or general arithmetic circuits with addition and subtraction. The extremal statements below concern the stated model. We make no claim of historical priority for the underlying building blocks.

\section{A cut through the inversion wire}\label{sec:model}
Fix $m\ge2$ and $n\ge2$. The inputs $x_1,\ldots,x_n$ are known units in $\mathbb Z/m\mathbb Z$. The aggregate and its inverse are
\[
  Q=\prod_{j=1}^n x_j,\qquad z=Q^{-1}.
\]
Replacing the wire that returns $z$ by an independent formal input leaves a binary multiplication circuit with $n+1$ inputs and designated outputs
\begin{equation}\label{eq:cut}
 Q=\prod_{j=1}^n x_j,\qquad
 Y_i=z\prod_{j\ne i}x_j \quad(1\le i\le n).
\end{equation}
We require these equalities in the free commutative monoid on the displayed letters. After closing the wire we have $x_iY_i=zQ=1$ modulo $m$. Equal numerical inputs cause no exception because the variables are labeled by position.

A gate has two operands, each an input or a previous gate. There are no constants. Wires and reuse are free. The gate count $W$ excludes the single inversion. A \emph{pure} signal is independent of $z$. A \emph{mixed} signal contains $z$. We discard gates with no path to a designated output. Every remaining signal is squarefree, as repetition of a letter would persist to an output. Thus operands at each multiplication have disjoint supports. A mixed gate has one mixed and one pure operand, and every $Y_i$ has a unique path from $z$.

\headline{The routing rule}
The signal $z$ can feed arbitrarily many gates. Call its immediate successors \emph{seeds} and write $r$ for their number. Each other mixed signal may feed at most two gates. Pure signals have free fanout. There are no free copying gates to bypass the restriction. One way to realize this asymmetry is a broadcast line from an inversion unit followed by a network with two outgoing connections per returned product. The rule is a hypothesis of the intermediate tradeoff. We explicitly identify the conclusions that survive its removal.

\headline{Two measures of time}
Write $\ell_i$ for the number of multiplications on the unique path from $z$ to $Y_i$. A structural budget requires $\ell_i\le d_i$. In the elapsed-time model inputs arrive at round zero unless otherwise stated. The inverter starts when $Q$ is ready and takes $L$ nonnegative integral rounds. Every other gate finishes one round after its later operand. A pure factor may be late even when $\ell_i=1$. Let $T$ denote the latest output time. A structural budget limits distance, while $T$ includes waiting for both operands.

\subsection{The imported tree theorem}
For $s\ge2$ let a complement circuit on $s$ letters produce all $s$ products that omit exactly one letter. Set $H(s)=\lceil\log_2 s\rceil$. Define $\tau(2)=0$ and, for $s\ge3$ with $h=H(s)$, put
\begin{equation}\label{eq:tau}
 \tau(s)=
 \begin{cases}
  2h-3,&s\le 3\cdot 2^{h-2},\\
  2h-2,&s>3\cdot 2^{h-2}.
 \end{cases}
\end{equation}

\begin{theorem}[He, Cai and Zhou {\cite[Theorems 1, 3 and 4]{hcz}}]\label{thm:hcz}
The minimum number of binary gates in a complement circuit is $3s-6$. At equality the circuit consists of directed messages on an unrooted tree with $s$ labeled leaves and every internal degree equal to three. Its maximal input-to-output distance is the diameter of that tree minus one. The least such distance at equality is $\tau(s)$.
\end{theorem}
The case $s=2$ consists of a single undirected edge with the two input messages. For $s\ge3$ each directed edge $u\to v$ carries the product of the leaves on the $u$ side of the edge. At an internal vertex, multiplying the other two incoming messages produces the outgoing message in a given direction. There are $s-2$ internal vertices and three multiplications per vertex. A signal entering an internal vertex has exactly two uses. A message entering a leaf is an output. The leaves reachable from any directed message are precisely those on its receiving side.

To check applicability, unfold any designated output of a formal complement circuit into its expression tree. Squarefreeness ensures that every required input occurs once. Merging common subexpressions puts these trees in the class of \cite{hcz}. At minimum work there cannot be duplicate copies of a common subtree, since merging them would decrease work. We apply this normalization to unrestricted complement circuits only, after any routing constraints have been set aside. In particular no fanout assumption is needed to invoke the lower bound.

\headline{Why the two cases in \eqref{eq:tau} occur}
An unrooted tree of maximum degree three and diameter $2a$ has at most $3\cdot2^{a-1}$ leaves, by counting from its central vertex. A tree of diameter $2a+1$ has at most $2^{a+1}$ leaves, by counting from its central edge. Both maxima are attained by filling all permitted branches. Pruning cherries, replacing two sibling leaves by their parent, interpolates the smaller sizes. The transition at three quarters of a power of two is responsible for a one-round difference in the scheduling theorem.

\section{Exact work for individual return depths}\label{sec:work}
For positive integers $d_1,\ldots,d_n$, define
\begin{equation}\label{eq:K}
 \mass(\mathbf d)=\sum_{i=1}^{n}2^{1-d_i},\qquad
 k(\mathbf d)=\max\{2,\ceil{\mass(\mathbf d)}\}.
\end{equation}
A request for the very next layer consumes one whole branch. A request for layer two consumes half a branch. The statement below makes this accounting exact, including the integer rounding.
\begin{theorem}[Return-depth tradeoff]\label{thm:work}
In the model of Section~\ref{sec:model}, the minimum multiplication count with $\ell_i\le d_i$ for all $i$ is
\begin{equation}\label{eq:work}
 \boxed{\quad W_{\min}(\mathbf d)=3n-5+k(\mathbf d).\quad}
\end{equation}
The minimum is attainable with exactly $k(\mathbf d)$ uses of $z$.
\end{theorem}

\subsection{A gate lost for each use of the inverse}
\begin{lemma}[Deletion]\label{lem:del}
Every circuit satisfying \eqref{eq:cut}, even with unrestricted fanout, obeys $r\ge2$ and
\[
 W\ge 3n-5+r .
\]
If equality holds, deleting $Q$ and contracting the $r$ seeds produces a minimum-work complement circuit on the $n$ ordinary letters.
\end{lemma}
\begin{proof}
A single seed would multiply $z$ by a nonempty product containing some $x_i$. Every output reached through that seed would then contain $x_i$, contradicting the expression for $Y_i$. Thus at least two seeds are necessary.

The product $Q$ is a sink because it contains every ordinary letter and no $Y_i$ does. Delete its final gate. Formally substitute the identity for $z$ and replace each seed $zp$ by its other operand $p$. This removes $r$ further gates. The remaining outputs are precisely the $n$ ordinary complements. Remove any dead gates and merge identical subexpressions if necessary. Theorem~\ref{thm:hcz} yields
\[
 3n-6\ \le\ W-1-r .
\]
At equality the circuit just after contraction already has minimum size. There can be no additional deletions or identifications.
\end{proof}
For later use, write $E=W-(3n-3)$. The proof gives the decomposition
\begin{equation}\label{eq:excess}
 E=(r-2)+\bigl(W-1-r-(3n-6)\bigr).
\end{equation}
The first term counts the extra immediate uses of $z$. The second measures the excess left on contracting them, including any resulting redundancy. Both terms are nonnegative. This identity locates where the work goes even when a circuit uses arbitrary pure products shared across many outputs.

\subsection{Binary capacity and an attaining construction}
\begin{proof}[Proof of Theorem~\ref{thm:work}]
Each mixed gate other than $z$ has a unique mixed predecessor, and the outputs are sinks. Removing $z$ leaves a forest rooted at the $r$ seeds. By the routing rule each vertex in this forest has at most two children. In a tree with root mass one, pass at most half the mass to each child. A leaf $i$ at distance $\ell_i-1$ from the seed can be assigned mass $2^{1-\ell_i}$. Their sum is at most one per tree, even if a vertex has only one child. Therefore
\[
  \mass(\mathbf d)\le\sum_i2^{1-\ell_i}\le r .
\]
Lemma~\ref{lem:del} now gives the lower bound.

For attainability let $k=k(\mathbf d)$. Sort the lengths $2^{1-d_i}$ in nonincreasing order and lay their half-open intervals consecutively from zero on $[0,k)$. Each left endpoint is a multiple of the current length because all earlier lengths are integer multiples of it. Consequently no interval crosses an integer boundary. In each unit interval, the assigned dyadic intervals give disjoint nodes of a binary tree, each at depth $d_i-1$. Take their prefix closure and suppress unary vertices. Each nonempty tree is full and the leaf depths can only decrease. If fewer than $k$ trees are occupied, split a nonsingleton tree at its root until there are $k$. This is possible since $k\le n$. Denote the resulting groups by $G_1,\ldots,G_k$.

Compute the product $P_j$ of each group by its own tree. Use an unrooted degree-three tree on the $k$ group products to obtain the complementary products
\[
 C_j=\prod_{a\ne j}P_a .
\]
Multiplying the two opposed messages on any edge gives $Q$ in one extra gate. When $z$ returns, form $zC_j=P_j^{-1}$ for every group. If an internal product $ab$ has inverse $v$, the two products $bv$ and $av$ are inverses of $a$ and $b$, respectively. Applying this identity down the group tree uses one mixed layer per edge and respects fanout two. The path to leaf $i$ uses at most $1+(d_i-1)$ multiplications.

A full binary tree with $t$ leaves has $t-1$ internal vertices. Its upward and downward passes use $3(t-1)$ gates together. Thus the group passes, ordinary complement circuit, final gate for $Q$, and seed gates cost
\[
  3(n-k)+(3k-6)+1+k=3n-5+k .
\]
All pure gates may be computed before the inverse is used. This proves structural feasibility. Section~\ref{sec:time} accounts for their actual completion times.
\end{proof}

\headline{An unequal example}
Take nine inputs with budgets $(1,2,2,3,3,3,3,4,4)$. Their demand is $1+1+1+1/4=13/4$. Four groups suffice. One group holds the urgent singleton, the next holds the two layer-two requests, the third holds the four layer-three requests and the last holds the remaining pair. The pair finishes in layer two, earlier than required. The exact work is $26$, two multiplications beyond the minimum of $24$. Uniformly insisting on layer one would cost $31$.

\begin{corollary}[Immediate outputs]\label{cor:immediate}
If a specified set of $s$ outputs must be available at structural depth one and all others have unconstrained depth, the exact work even with unrestricted fanout is
\[
 3n-5+\max\{2,\ s+\mathbf 1_{\{s<n\}}\}.
\]
In particular, making every output immediate costs $4n-5$.
\end{corollary}
\begin{proof}
Every immediate output is a distinct seed and cannot feed another output. If any output remains, one further seed is required. Lemma~\ref{lem:del} applies. For the upper bound, make each urgent output a singleton group and, when nonempty, use the other inputs as one group. Split a group if needed to reach two. The same construction as above achieves the bound.
\end{proof}

\headline{A consequence of rounding}
The final request can be free. If $n-1$ outputs must be immediate, the remaining output requires its own branch anyway. Requiring all $n$ therefore costs the same. In the opposite direction the first immediate request is also free, since at least two branches have to exist. This statement concerns work alone. Demanding an early output can lengthen the path to $Q$.

\begin{corollary}[Common return depth]\label{cor:hom}
Let $1\le d\le H(n)$, $b=d-1$, $B=2^b$ and $k=\lceil n/B\rceil$. The minimum work is $3n-5+k$. For $d\ge H(n)$ it is $3n-3$. Equivalently, with an allowance of $e\ge0$ extra multiplications above $3n-3$, the smallest possible maximum return depth is
\[
  1+\max\{0,\ceil{\log_2(n/(e+2))}\}.
\]
\end{corollary}
\begin{proof}
Substitute the common budget in \eqref{eq:K}. For the inverse statement the required condition on depth is $n\le(e+2)2^{d-1}$.
\end{proof}

\section{Elapsed time at the minimum work}\label{sec:time}
Set $H=H(n)$. The structural lower bound alone cannot tell whether there is time to finish the pure multiplications. In this section the $n$ inputs are ready at zero. We minimize elapsed time among circuits meeting a common depth budget $d$ and using exactly the least work for that budget.
\begin{theorem}[Elapsed-time frontier]\label{thm:time}
For $1\le d\le H$ and $L\ge0$, let $k=\lceil n/2^{d-1}\rceil$. At work $3n-5+k$ and maximum return depth at most $d$, the optimal completion time is
\begin{equation}\label{eq:time}
 \boxed{\quad T_*=\max\{H+L+d,\ \tau(n)+1\}.\quad}
\end{equation}
In particular the least inversion duration for which the complementary work adds no stall to $H+L+d$ is $\max\{0,\tau(n)+1-H-d\}$.
\end{theorem}
The diameter term has a subtle extra round. Deleting the seeds gives a bound of $\tau(n)$ immediately. The proof must show that \emph{some} longest path in the contracted circuit actually crosses a restored multiplication. In general the different seeds need not represent a partition of the raw input factors. We derive enough of that structure from equality.

\subsection{The lower bound}
The product $Q$ cannot be ready before round $H$ because a binary tree of height $a$ contains at most $2^a$ leaves. From capacity and deletion, at the work in the theorem the number of seeds is exactly $k$, and the contracted circuit is optimal. Some output has depth $d$. For $d=1$ this is immediate. Otherwise if every depth were at most $d-1$, the seeds could serve at most $kB/2$ outputs, with $B=2^{d-1}$. But $kB/2\le(k-1)B<n$. Hence $T\ge H+L+d$.

For $k=2$ we have $d=H$ and $\tau(n)+1\le 2H$. The first bound suffices. For $k\ge3$ let $\mathcal T$ be the unrooted tree of the contracted circuit supplied by Theorem~\ref{thm:hcz}. The following lemma tracks the direction of the messages in that tree.

\begin{lemma}[Localization after contraction]\label{lem:local}
Let $G_j$ be the set of outputs reached from seed $zp_j$ before contraction. There is a vertex $v_j$ in $\mathcal T$ at distance at most $b=d-1$ from all leaves of $G_j$. If $|G_j|>B/2$, every path in the contracted circuit from an input outside $G_j$ to an output in $G_j$ traverses the message $p_j$ and gains one multiplication upon restoring the seeds.
\end{lemma}
\begin{proof}
After contraction the pure operand $p_j$ is a directed message $u_j\to v_j$. It may be a raw input or an output. The path formerly starting at the seed continues from this message to each leaf of $G_j$. In the message tree a move from one directed edge to the next costs exactly one multiplication. Thus the remaining path length is the distance from $v_j$ to that leaf, at most $b$.

If $b=0$, the message enters the output leaf itself. Otherwise a group with more than $2^{b-1}$ leaves must use both children of its seed, since one child could carry at most $2^{b-1}$ leaves. In the optimal contracted circuit the message $p_j$ then uses both of its outgoing edges for those two children. Every subsequent gate along these paths was mixed, so all of its uses were in the same group. Consequently the entire receiving side of the directed edge consists of $G_j$. A path from outside this side to a leaf in it has to cross the edge in its stated direction. Restoring the seed inserts the multiplication by $z$ on that path. The same conclusion holds when the message itself was the output at $b=0$.
\end{proof}

There is at most one group of size at most $B/2$. Indeed, two such groups would give a total at most $(k-2)B+B=(k-1)B$, less than $n$. Since $k\ge3$ we have $n>2B$. A tree of diameter at most $2b+1$ can have at most $2^{b+1}=2B$ leaves. Thus a diametral pair in $\mathcal T$ is separated by more than $2b$. Its endpoints cannot belong to a single $G_j$ by Lemma~\ref{lem:local}. At least one endpoint belongs to a group of size greater than $B/2$. Orient the path toward that endpoint.

The corresponding input-to-output path in the contracted circuit has length $\operatorname{diam}(\mathcal T)-1\ge\tau(n)$. The lemma adds one gate back along this very path. Waiting for the inverse can only delay it. This proves $T\ge\tau(n)+1$.

\subsection{Simultaneous attainment}
\begin{lemma}[Choosing an edge]\label{lem:edge}
For $s\ge2$ group products ready together at time zero there is a $3s-6$ gate complement tree and one additional gate for their product such that the complements finish by $\tau(s)$ and the product by $H(s)$.
\end{lemma}
\begin{proof}
For $s=2$ multiply the two inputs and use each input as the other one's complement. For $s\ge3$ write $h=H(s)$. If $s\le3\cdot2^{h-2}$, place $2^{h-1}$ leaves on one side of a central edge, split evenly at its endpoint. Put the remaining $s-2^{h-1}$ leaves on the other side, in a binary tree of height at most $h-2$ measured from that side's endpoint. A singleton endpoint is itself a leaf. From the first endpoint every leaf is within $h-1$ edges. The diameter is therefore at most $2h-2$.

For $s>3\cdot2^{h-2}$ split the leaves as evenly as possible across an edge, using balanced trees on each side. Each side has height at most $h-1$, so the diameter is at most $2h-1$. Both constructions give the required complement bound by \eqref{eq:tau}. In either case the two opposed messages on the designated edge are ready by $h-1$, so their product is ready by $h$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:time}]
Use $k-1$ groups of size $B$ and one group of size $n-(k-1)B$. Choose binary trees of height at most $b$ for these groups. All their products are ready by $b$. By Lemma~\ref{lem:edge} on the $k$ products, $Q$ is ready by $b+H(k)=H$. The group complements are ready by $b+\tau(k)$. A seed multiplication and its local recovery tree take at most $1+b=d$ further rounds. Consequently
\begin{equation}\label{eq:timeup}
 T\le \max\{H+L+d,\ 2b+\tau(k)+1\}.
\end{equation}
For $k=2$, the second term is $2H-1$, below the first. For $k\ge3$ we have $H(k)=H-b\ge2$. The threshold $3\cdot2^{H-2}$ is divisible by $2^b$, so
\[
 n\le3\cdot2^{H-2}\quad\Longleftrightarrow\quad
 \ceil{n/2^b}\le3\cdot2^{H-b-2}.
\]
The same case of \eqref{eq:tau} applies on both scales. Hence $\tau(n)=2b+\tau(k)$, proving that \eqref{eq:timeup} matches the lower bound. The work is exactly that of Theorem~\ref{thm:work}.
\end{proof}

\subsection{When a shorter path stops helping}
For $n=2^h$ and $h\ge2$ the frontier simplifies to
\[
 W_{\min}=3\cdot2^h-5+2^{h-d+1},\qquad
 T_*=\max\{h+L+d,\,2h-1\}.
\]
Each return layer removed doubles the required number of seeds. When $h+L+d\le 2h-1$, any further reduction of $d$ increases the least work without lowering $T_*$ at that work. This gives a concrete case in which minimizing the return depth is a poor proxy for minimizing latency.

\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$d$&Seeds& $W_{\min}$ & $T_*, L=1$ & $T_*, L=4$ & Stall-free $L$ from\\
\midrule
1 & 64 & 251 & 11 & 11 & 4\\
2 & 32 & 219 & 11 & 12 & 3\\
3 & 16 & 203 & 11 & 13 & 2\\
4 & 8  & 195 & 11 & 14 & 1\\
5 & 4  & 191 & 12 & 15 & 0\\
6 & 2  & 189 & 13 & 16 & 0\\
\bottomrule
\end{tabular}
\end{center}
\noindent{\small\textbf{Table 1.} Sixty-four inputs. Each row optimizes time subject to the displayed depth cap and its minimum work. The last column gives the smallest integral $L$ at which every required cofactor can be hidden behind the critical path.}

\medskip
With $L=1$, choosing four layers instead of one saves $56$ multiplications at the same completion time of $11$. With $L=4$, one layer saves three rounds over four layers at that same work premium. These are comparisons between specified classes of circuits. Increasing work while keeping a fixed depth cap could yield other completion times.

\headline{An off-power example}
For $n=23$ and $d=3$, $H=5$, $B=4$ and $k=6$. The groups have sizes $4,4,4,4,4,3$. Formula~\eqref{eq:tau} gives $\tau(23)=7$ and $\tau(6)=3$. The least work is $70$ and the completion time is $8+L$. Increasing the batch to $25$ changes $k$ to $7$ and $\tau(25)$ to $8$, so an inverter of duration zero now leaves a one-round stall. The aggregate product still has height five. This is the three-quarter threshold of the unrooted tree appearing in the closed circuit.

\section{Comparison with one-layer complement schedules}\label{sec:compare}
For a power of two, a useful baseline keeps every complement local as long as possible. Compute the $n-1$ ordinary products of a balanced tree. In a pair, the complement of an input is its sibling. For each larger subtree, multiply every previous within-child complement by the product of the opposite child. This uses $n$ additional multiplications at each of the $h-1$ levels above pairs. A final $n$ multiplications recover the inverses. The resulting count is
\begin{equation}\label{eq:direct}
 W_{\rm level}=(n-1)+n(h-1)+n=n(h+1)-1.
\end{equation}
Each level doubles the covered block size, so the pure complementary products are ready by $h$. This organization gives the multiplication counts of the $8$- and $16$-input layouts in Figures 1 and 3 of Visegr\'ady \cite{vise}. Equation~\eqref{eq:direct} specifies the general baseline used here. We do not attribute an optimality claim to those figures.

Our degree-three tree shares the product outside an entire block before descending inside it. Each outgoing edge message is computed once even if many final outputs use it. The resulting one-layer work is $4n-5$ and the pure complementary products are ready by $2h-2$. Therefore, when $L\ge h-2$, both circuits finish by $h+L+1$, and the reduction in multiplication count is
\begin{equation}\label{eq:delta}
 \Delta=n(h-3)+4 .
\end{equation}
For $h\ge3$ this difference is strictly positive. For smaller $L$ the level construction has the advantage that it can finish sooner. Theorem~\ref{thm:time} gives the exact stall at minimum work.

\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
Inputs & Level construction & Minimum & Saved gates & $L$ for equal time\\
\midrule
  4 & 11 & 11 & 0 & $\ge 0$\\
  8 & 31 & 27 & 4 & $\ge 1$\\
 16 & 79 & 59 & 20 & $\ge 2$\\
 32 & 191 & 123 & 68 & $\ge 3$\\
 64 & 447 & 251 & 196 & $\ge 4$\\
256 & 2303 & 1019 & 1284 & $\ge 6$\\
\bottomrule
\end{tabular}
\end{center}
\noindent{\small\textbf{Table 2.} Equal post-inversion depth of one. Each column counts every multiplication, including preparation of $Q$. The inversion is common to both circuits. Times assume enough concurrent multipliers.}

\headline{Where the twenty multiplications go}
For sixteen inputs the baseline uses $15$ aggregate-tree gates, three sets of $16$ complement gates and $16$ final gates. In the minimum circuit the $42$ directed-message gates already include both halves of $Q$. Adding a single multiplication to join them and $16$ final gates gives $59$. Counting a separate $15$-gate reduction on top of the $42$ messages would lose most of the benefit. The ratio $20/79$ is approximately $25.3\%$. A finite bank of multipliers may schedule the two graphs differently, so this fraction measures gate reduction alone.

\subsection{An explicit eight-input circuit}
For a fully specified example, write $A=x_1x_2$, $B=x_3x_4$, $C=x_5x_6$, $D=x_7x_8$, $U=AB$ and $V=CD$. Compute $Q=UV$. The four products outside each pair are $BV, AV, DU, CU$. For the first pair the two individual complements are $x_2(BV)$ and $x_1(BV)$. For the next three pairs use the same local rule with their respective outside products.

\par\noindent\begin{minipage}{\linewidth}
\begin{center}
\begin{tabular}{@{}clrr@{}}
\toprule
Round & Newly available values & Gates & Cumulative\\
\midrule
1 & $A,B,C,D$ & 4 & 4\\
2 & $U,V$ & 2 & 6\\
3 & $Q,\ BV,\ AV,\ DU,\ CU$ & 5 & 11\\
4 & Eight single-omission products & 8 & 19\\
$\max(4,3+L)+1$ & Eight inverses & 8 & 27\\
\bottomrule
\end{tabular}
\end{center}
\noindent{\small\textbf{Table 3.} The single inversion starts after round three and takes $L$ rounds. The final row waits for the inverse and the eight individual complementary products.}
\end{minipage}\par

\medskip
The same example exhibits the intermediate point $d=2$. Keep the four pair complements ready in round three. Multiply those four products by $z$ and propagate the four pair inverses to their two children. This costs $11+4+8=23$ multiplications. The minimum unrestricted-depth tree uses $21$. Thus the first layer saved costs two multiplications and the second costs four.

\section{A recursive schedule for a short inversion}\label{sec:fast}
For a single return layer, the smallest possible elapsed time in our model is $h+L+1$ when $n=2^h$. Section~\ref{sec:compare} achieves this time by a level construction for every $L$ and by a minimum-work construction for $L\ge h-2$. We now interpolate using an explicit split rule. He, Cai and Zhou \cite[Constructions 3 and 4]{hcz} already compose inner and outer complement circuits and optimize over a larger range of decompositions. Our aim here is a closed rule for the equal-block subfamily with a fixed aggregate deadline. It admits a simple count and requires no search over splits.

\subsection{How to spend one round twice}
Let the pure task at parameters $(h,s)$ produce the product of $2^h$ letters by round $h$ and every complementary product by round $h+s$. The top call has $s=L$. At a terminal call $h\le s+2$, ordinary directed messages suffice by Lemma~\ref{lem:edge} and require $3\cdot 2^h-5$ gates including the one for the full product. This includes $h=1$.

At a nonterminal call, choose $g$ with $1\le g\le s+1$ and form $K=2^g$ equal blocks. Each block contains $2^b$ letters with $b=h-g$. Run a pure task independently on each block. A directed-message tree on the $K$ block products then forms the total product and all outside-block products. Finally multiply each local complementary product by its outside-block product, once per original input. The product of all inputs arrives by $b+g=h$.

The outside-block products finish by $b+2g-2$. Including the final join gives $h+g-1\le h+s$. The local complementary products need only finish by $h+s-1=b+(s+g-1)$. Thus the child call has slack $s+g-1$. Choosing the largest permitted split $g=s+1$ doubles this slack. All calls within a level use the same split. We call this the equal-block family, with terminal calls as prescribed above.

\begin{theorem}[Largest feasible split]\label{thm:fast}
Let $n=2^h$, $h\ge1$. Among the equal-block schedules just defined the largest permitted split at every level minimizes work. Define $t$ as the least nonnegative integer for which
\begin{equation}\label{eq:stop}
 h+L\le 2^{t+1}L+t+2,\qquad
 p_j=(2^j-1)L+j .
\end{equation}
One inverse and $W_{\rm rec}$ multiplications suffice to finish every output by round $h+L+1$, where
\begin{equation}\label{eq:fast}
 W_{\rm rec}=4n-5+\sum_{j=1}^t\bigl(n-2^{p_j+1}\bigr).
\end{equation}
For $L=0$ this equals $n(h+1)-1$. For fixed $L\ge1$ it is $O(n(1+\log_2 h))$, and for $L$ at least a fixed positive fraction of $h$ it is $O(n)$.
\end{theorem}
\begin{proof}
Let $N=2^a$ be a current subproblem size. If each child is charged its terminal work for the moment, a split into $K$ blocks changes the charge by
\[
 K(3N/K-5)+(3K-5)+N-(3N-5)=N-2K.
\]
At a nonterminal call $g\le s+1\le a-2$, so this is positive. Write $p$ for the cumulative number of bits split off so far, starting at zero. At level $j$ starting with $j=0$ the current exponent is $h-p$ and the slack is $L+p-j$. If the next cumulative value is $p'$, summing the extra charge over all $2^p$ calls gives $n-2^{p'+1}$.

At each level a permissible next cumulative value satisfies $p'\le 2p+L-j+1$, an increasing function of $p$. Induction shows that the largest-split policy has the greatest cumulative value at every common level. The stopping condition $h-p\le L+p-j+2$ becomes easier as $p$ increases. Hence that policy stops no later than any competitor. It pays no more on every common level and avoids any further positive charges. This proves optimality within the family.

For the largest split the slack at level $j$ is $2^jL$, and summing the split sizes gives $p_j=(2^j-1)L+j$. Substituting these into the stopping condition gives \eqref{eq:stop}. Add the extra charges to $3n-5$ pure gates and $n$ final multiplications by $z$ to obtain \eqref{eq:fast}. All pure complements arrive by $h+L$, so the return layer incurs no stall.

For $L=0$ we have $t=\max(0,h-2)$ and $p_j=j$. Summing the geometric part of \eqref{eq:fast} gives the stated count, also directly valid for $h=1$. For $L\ge1$ it suffices to take $t=\lceil\log_2(1+h/L)\rceil$ in the stopping inequality. Each level adds at most $n$ gates, proving both growth bounds.
\end{proof}

\headline{What the recurrence buys}
For $n=256$ and $L=1$, the outer call first separates four blocks. Each has $64$ inputs and slack two. The next level separates eight subblocks of eight inputs inside each block. These $32$ innermost calls can use minimum-work trees. The accumulated split exponents are $2$ and $5$, so the total count is
\[
  1\,019+(256-8)+(256-64)=1\,459.
\]
The level construction uses $2\,303$. Both finish in round ten. At $1\,019$ multiplications, Theorem~\ref{thm:time} instead gives round fifteen. Thus the recursive construction saves $844$ multiplications relative to the specified level construction at equal completion time. Its optimality proof is confined to the equal-block family.

\begin{center}
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$L$ & 0 & 1 & 2 & 3 & 4 & 5 & 6\\
\midrule
$W_{\rm rec}$ & 2303 & 1459 & 1259 & 1243 & 1211 & 1147 & 1019\\
Round of last output & 9 & 10 & 11 & 12 & 13 & 14 & 15\\
\bottomrule
\end{tabular}
\end{center}
\noindent{\small\textbf{Table 4.} Single-layer recovery for $256$ inputs with the aggregate ready in round eight. The recursive schedules meet the earliest possible completion time for each displayed inversion duration.}

\section{The cost of sharing a tree in both directions}\label{sec:joint}
Inputs may be produced at different times by an earlier calculation. Some inverses may be needed at the start of long subsequent computations. Write $a_i$ for the arrival time of input $i$, and $q_i$ for the amount of independent work following its output. All these offsets are nonnegative integers. The objective is the latest finishing time including those tails. In this section we impose the absolute minimum work $3n-3$, with no depth cap and no fanout rule.

\begin{lemma}[A common tree is forced]\label{lem:shared}
At $3n-3$ multiplications, every circuit in \eqref{eq:cut} is described by a single full rooted binary tree on the ordinary inputs. If its leaf depths are $h_i$, its earliest possible finish including tails is
\begin{equation}\label{eq:obj}
  L+\max_i(a_i+h_i)+\max_i(q_i+h_i).
\end{equation}
\end{lemma}
\begin{proof}
Apply Theorem~\ref{thm:hcz} directly to the $n+1$ letters, including $z$. The work is $3(n+1)-6$, the equality case. Remove the leaf $z$ from the unrooted tree and use its neighbor as the root. The message toward $z$ is $Q$. An ordinary input at depth $h_i$ takes $h_i$ multiplications to reach that message. After inversion, the message from $z$ takes $h_i$ multiplications to reach the output for $i$. The pure siblings used on this path are subproducts of the same reduction tree and are already ready when $Q$ is ready. This proves \eqref{eq:obj}. Conversely every full rooted binary tree yields such a circuit by attaching the leaf $z$ at its root.
\end{proof}

Define the separately optimal budgets
\[
 A_0=\ceil{\log_2\left(\sum_i 2^{a_i}\right)},\qquad
 S_0=\ceil{\log_2\left(\sum_i 2^{q_i}\right)}.
\]
For trial budgets $A,S$ define
\begin{equation}\label{eq:joint}
 F(A,S)=\sum_i\max\{2^{a_i-A},\,2^{q_i-S}\}.
\end{equation}
Each term gives the fraction of the root capacity needed to respect both bounds at a single leaf. In particular $\max$ is taken before summing. Taking the maximum of the two separate sums would allow different trees for the two directions.

\begin{theorem}[Four tests and a sharp two-layer loss]\label{thm:joint}
A common tree with $\max_i(a_i+h_i)\le A$ and $\max_i(q_i+h_i)\le S$ exists exactly when $F(A,S)\le1$. The optimum of \eqref{eq:obj} over minimum-work circuits is
\[
 L+A_0+S_0+\epsilon,\qquad
 \epsilon=\min_{\substack{u,v\in\{0,1\}\\ F(A_0+u,S_0+v)\le1}}(u+v).
\]
Each of $0,1,2$ occurs. In particular the loss of two cannot be improved to one.
\end{theorem}
\begin{proof}
A leaf has upper depth bound $c_i=\min\{A-a_i,S-q_i\}$. In any full binary tree $\sum_i 2^{-h_i}=1$. Necessity follows from $h_i\le c_i$ and $2^{-c_i}=\max\{2^{a_i-A},2^{q_i-S}\}$. Conversely if the sum is at most one, every $c_i$ is positive since $n\ge2$ and the other terms are positive. Pack the lengths $2^{-c_i}$ into the unit interval as in Theorem~\ref{thm:work}. Suppressing unary vertices leaves a full tree with $h_i\le c_i$.

The same argument for one direction at a time gives $A\ge A_0$ and $S\ge S_0$. At their separate optima each one-sided sum is at most one. Hence
\[
 F(A_0+1,S_0+1)=\tfrac12 F(A_0,S_0)
 \le\tfrac12\left(\sum_i2^{a_i-A_0}+\sum_i2^{q_i-S_0}\right)\le1 .
\]
Thus two extra layers always suffice. Any strictly better solution uses zero or one extra layer, so its pair of budgets is among the four tested. The examples below show sharpness.
\end{proof}

\subsection{How conflicting priorities create the loss}
If $a=q$, the two vectors of normalized weights agree and $\epsilon=0$. For $a=(1,0,0)$ and $q=(0,1,0)$ both separate budgets equal two. Their joint demand is $5/4$. Raising the first budget by one brings the demand down to one, so $\epsilon=1$.

For a loss of two, take $a=(2,1,0,0)$ and $q=(0,0,1,2)$. Both separate budgets equal three. The following table shows the demands in units of $1/16$.
\begin{center}
\begin{tabular}{@{}crrrrc@{}}
\toprule
$(A,S)$ & Input 1 & Input 2 & Input 3 & Input 4 & $F(A,S)$\\
\midrule
$(3,3)$ & 8 & 4 & 4 & 8 & $24/16$\\
$(4,3)$ & 4 & 2 & 4 & 8 & $18/16$\\
$(3,4)$ & 8 & 4 & 2 & 4 & $18/16$\\
$(4,4)$ & 4 & 2 & 2 & 4 & $12/16$\\
\bottomrule
\end{tabular}
\end{center}
A balanced four-leaf tree attains $A=S=4$. Each separate optimization wants its own depth-one leaf. Even after relaxing only one budget by a layer the requirements still overfill a common tree. This proves the claimed sharpness.

\headline{An overlap criterion}
Write $p_i=2^{a_i-A_0}$ and $s_i=2^{q_i-S_0}$. Define $\|v\|_1=\sum_i |v_i|$. The identity $2\max(x,y)=x+y+|x-y|$ gives the equivalent zero-loss condition
\begin{equation}\label{eq:overlap}
 \|p-s\|_1\le(1-\|p\|_1)+(1-\|s\|_1).
\end{equation}
Thus the discrepancy between the two profiles must fit inside the combined slack due to rounding. When both one-sided sums are exactly one, zero loss requires $p=s$. In that case the loss is at most one precisely if $p_i\le2s_i$ for every $i$ or $s_i\le2p_i$ for every $i$. Indeed $\sum_i\max(p_i/2,s_i)\le1$ with $\sum_i s_i=1$ forces each maximum to equal $s_i$, and the reverse test is symmetric. The preceding four-input example violates both pointwise inequalities.

\subsection{Several possible workloads on a single tree}
Suppose a tree must remain fixed under $t$ possible timing profiles. For profile $j$, let $w_{ji}$ be its offsets and $A_j$ its separately optimal budget. Require all $t$ maxima to stay within the same additive slack $s$ of their own optima. The common-tree test yields a closed answer.
\begin{proposition}[Uniform robustness]\label{prop:robust}
The least nonnegative integral slack is
\[
 s_*=\max\left\{0,\ceil{\log_2\left(\sum_i\max_{1\le j\le t} 2^{w_{ji}-A_j}\right)}\right\}
 \le \ceilog{t}.
\]
For every $t$ there is an instance attaining the upper bound.
\end{proposition}
\begin{proof}
The depth bound on leaf $i$ is $\min_j(A_j+s-w_{ji})$. The Kraft sum is therefore $2^{-s}$ times the sum in the formula. Each individual sum is at most one, giving the bound by $t$.

For $t\ge2$, choose an integer $p\ge2$ so large that $t(1-2^{-p})>2^{\lceil\log_2 t\rceil-1}$. Give each profile its own disjoint block of $2^p-1$ leaves. On that block put offset $M$, and elsewhere put zero. Choose the nonnegative integer $M$ so that $2^M$ is at least the number of leaves outside one block. The weight sum for every profile lies in $(2^{M+p-1},2^{M+p}]$ provided $p\ge2$. Hence its separate budget is $M+p$, each private leaf contributes $2^{-p}$ to the maximum, and the sum of maxima is $t(1-2^{-p})$. The asserted lower bound follows. For $t=1$ the optimum is zero.
\end{proof}
This extension gives a use for the same construction when it is expensive to change the wiring between batches. It minimizes the worst excess over individual budgets. Theorem~\ref{thm:joint} instead minimizes the sum of the forward and return budgets for one pair of profiles.

\section{Constructing and checking the schedules}\label{sec:validation}
\subsection{Integer implementation of the capacity test}
For a depth profile let $D=\max_i d_i$. In units of $2^{1-D}$ each group has $2^{D-1}$ slots and request $i$ needs $2^{D-d_i}$ slots. This removes floating-point rounding from \eqref{eq:K}. The following pseudocode returns a forest and the work certificate. Leaf labels travel with the sorted requests.

\begin{verbatim}
B = 2^(D-1)
s = 0
for i in nondecreasing order of d[i]:
    w = 2^(D-d[i])
    group = floor(s/B)
    position = (s mod B)/w
    insert i at node position of level d[i]-1 in group
    s = s+w
k = max(2, ceil(s/B))
suppress vertices with one child
while fewer than k occupied roots:
    replace a nonsingleton root by its two children
return the forest, 3*n-5+k
\end{verbatim}

The positions in a level start at zero. Divisibility ensures that each position is integral. Sorting costs $O(n\log n)$ comparisons. If the codewords are materialized, the construction also takes $O(\sum_i d_i)$ bit visits. The final compressed forest has $2n-k$ vertices. Arbitrarily large deadlines need not produce arbitrarily large codewords. Within any feasible group, unary suppression gives a full tree with at most $n-1$ internal vertices. Hence one can cap all $d_i$ at $n$ without affecting feasibility or the optimal work. The analogous cap for the common tree in Theorem~\ref{thm:joint} is $n-1$ on ordinary leaf depths.

\subsection{Exhaustion of small circuits}
The accompanying file \texttt{anc/check.py} enumerates expression trees for all designated outputs before closing the inversion wire. For $n=4$ each product contains four distinct letters. There are $15$ labeled full binary trees per product when child order is ignored. The five outputs therefore give $15^5=759\,375$ tuples. The enumerator interns identical unordered expression trees, follows the unique mixed predecessor of each mixed gate, and excludes mixed fanout above two except at $z$.

\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
$n$ & Expression tuples & Passing fanout test & Depth profiles\\
\midrule
2 & 1 & 1 & 1\\
3 & 81 & 81 & 8\\
4 & 759\,375 & 743\,175 & 81\\
\bottomrule
\end{tabular}
\end{center}
\noindent{\small\textbf{Table 5.} Profiles use all ordered vectors in $\{1,\ldots,n-1\}^n$. Counts refer to expression tuples, without taking a quotient by permutations of the inputs.}

\medskip
For every listed profile the best observed work agrees with Theorem~\ref{thm:work}. For each common depth $1\le d\le H(n)$ at that work the least observed time also agrees with \eqref{eq:time} at $L=0,1,2,3$. The enumeration merges syntactically identical subtrees. Keeping redundant mixed copies could alter fanout, so the enumeration is a check on this explicit family. The mathematical lower bound applies even to circuits with such copies.

\subsection{Gate-level execution}
A second calculation builds the actual multiplications in the proof of Theorem~\ref{thm:time}. It records the two operands, completion time, mixed depth and mixed fanout for each multiplication, and evaluates the circuit modulo $m$. The only inverse operation in a schedule is applied to $Q$. Each returned residue is checked by directly multiplying it by the corresponding original input.

The range is $2\le n\le257$ and $1\le d\le H(n)$, with $(L,m)$ equal to $(0,35)$, $(1,97)$, $(2,256)$ and $(8,2310)$. Inputs are deterministic units with repetitions allowed. Across $7\,208$ schedules, the program checks the multiplication count, inversion start time, depth, return time, fanout and every inverse identity. This exercises the powers of two, both sides of the three-quarter threshold, and the change in height just above $256$. The values of $L$ are model inputs.

The program also constructs the recursive schedule for $1\le h\le12$ and $0\le L\le h$. For these $90$ cases it checks all modular outputs, compares the number of constructed gates to \eqref{eq:fast}, and independently minimizes the cost recurrence over all allowed split sizes by dynamic programming. It checks that the aggregate is ready at $h$ and every answer at $h+L+1$. The last output line reproduces the counts in Table 4.

\subsection{Independent check of the four tests}
There are two possible unlabelled depth patterns for a full binary tree on four leaves, namely $(2,2,2,2)$ and $(1,2,3,3)$. For every ordered pair $a,q\in\{0,1,2,3\}^4$, the checker minimizes \eqref{eq:obj} over all distinct permutations of these two patterns. It compares that result to the four tests without using the packing algorithm. Among $65\,536$ pairs the observed penalties $0,1,2$ occur $38\,344$, $25\,992$ and $1\,200$ times, respectively. These counts describe the finite grid only.

\subsection{What Lean certifies}
The companion development \texttt{Frontier.lean} uses Lean 4.19.0 and its standard library. The following correspondences specify exactly which steps are checked by the kernel.

\begin{center}
\begin{tabular}{@{}p{.34\linewidth}p{.61\linewidth}@{}}
\toprule
Declaration & Mathematical content\\
\midrule
\texttt{capacity}, \texttt{forest} &
Induction on a routing tree with zero, one or two children bounds its scaled leaf demand. Summation gives the forest bound.\\[.4em]
\texttt{work\_lower} &
Combines that bound with explicit hypotheses on gate deletion, root degree and the residual complement count.\\[.4em]
\texttt{packing\_iff} &
For sorted exponents, aligned consecutive blocks fit precisely when their integer ceiling demand fits.\\[.4em]
\texttt{construction\_work} &
The four terms counting the construction sum to the claimed work.\\[.4em]
\texttt{at\_most\_one\_small} &
Two groups of at most half capacity contradict the least possible group count.\\[.4em]
\texttt{joint\_bound}, \texttt{two\_extra} &
The sum of coordinatewise maxima is bounded by the sum of the two separate demands, giving the factor of two.\\[.4em]
\texttt{split} &
The two recovery identities hold for natural representatives with modular reduction.\\
\bottomrule
\end{tabular}
\end{center}

The graph-to-forest translation, the cited optimal-tree theorem, the geometric localization of a long path, and the translation of aligned intervals to a compressed code tree are arguments in the text. In particular \texttt{work\_lower} takes the deletion inequalities as hypotheses. The Lean file is a partial verification. The checker can be run with \texttt{python3 anc/check.py} with assertions enabled. The proof file is checked separately with \texttt{lean --trust=0 -DwarningAsError=true Frontier.lean}.

\section{Where the fanout assumption matters}\label{sec:limits}
The work bound for immediate outputs survives arbitrary fanout. So does the complete minimum-work result for the two timing profiles. At intermediate budgets the counting proof uses binary fanout only when bounding the mass of the mixed forest. There is a precise way to isolate the missing argument.

\begin{proposition}[A criterion for unrestricted fanout]\label{prop:question}
Formula~\eqref{eq:work} holds for \emph{every} positive integral depth vector in the unrestricted cut model if and only if every such circuit satisfies
\begin{equation}\label{eq:open}
 \sum_{i=1}^{n} 2^{1-\ell_i}\ \le\ 2+W-(3n-3).
\end{equation}
Therefore a counterexample must have positive excess in the contracted complement circuit and at least one mixed product with more than two outgoing uses.
\end{proposition}
\begin{proof}
If the formula holds, give the circuit its own depth vector as budget and rearrange its work lower bound. Conversely \eqref{eq:open} implies the ceiling lower bound because its right side is integral. The lower bound $3n-3$ follows from Lemma~\ref{lem:del}, and the construction of Theorem~\ref{thm:work} is still available.

For the last assertion, if contraction leaves no excess, the ordinary complement circuit is a minimum circuit. Every nonoutput message has exactly two uses in that circuit. Each seed is identified with a message, so its original downstream uses number at most two. The later mixed gates also have at most two uses. Hence the binary capacity bound applies. It also applies directly whenever all mixed products already have fanout at most two.
\end{proof}

We leave \eqref{eq:open} as a question for arbitrary fanout. A nonbinary branch increases the possible leaf mass, but it can require additional pure products. The unresolved issue is whether those products must always account for the increase. A second question is to minimize work for a fixed \emph{elapsed} deadline when the resource bound in \eqref{eq:time} forces a stall. Table 2 gives one alternative construction for that regime. A third question is to refine the model by bounding the number of simultaneous multipliers. With $P$ multipliers the work bound alone forces at least $\lceil W/P\rceil$ rounds, and a single final wave of $n$ outputs requires $P\ge n$. Neither observation settles how to interleave the pure work with inversion.

\headline{Conclusion}
The return path of a shared inverse has an exact price under a local fanout bound. The sum of dyadic demands determines the number of direct uses of that inverse. The complement circuit left by contraction controls whether the resulting work can finish on time. At the opposite endpoint of minimum work, two different timing profiles are coupled by a single tree. The overlap of their normalized weights decides whether that coupling is free or costs one or two rounds.


\begin{thebibliography}{9}
\bibitem{mont}
P.~L. Montgomery.
\href{https://doi.org/10.1090/S0025-5718-1987-0866113-7}{Speeding the Pollard and elliptic curve methods of factorization}.
\emph{Mathematics of Computation} \textbf{48} (1987), 243--264.
\bibitem{flint}
The FLINT team.
\href{https://flintlib.org/doc/algorithms/arithmetic/batch-inversion.html}{Simultaneous inversion}.
\emph{FLINT documentation}, accessed 22 December 2026.
\bibitem{vise}
T.~Visegr\'ady.
\href{https://arxiv.org/abs/2607.11337}{Low latency data-flow graphs for simultaneous modular inversion of many inputs}.
arXiv:2607.11337, 2026, Figures 1 and 3 and Section 2.
\bibitem{hcz}
X.~He, K.~Cai and L.~Zhou.
\href{https://arxiv.org/abs/2009.02535v3}{A class of optimal structures for node computations in message passing algorithms}.
arXiv:2009.02535v3, 2021, Sections III--IV and VI.
\bibitem{kraft}
L.~G. Kraft.
\href{https://dspace.mit.edu/entities/publication/77df9efd-cec6-4ae8-8b45-2a3a5e93d2ba}{\emph{A Device for Quantizing, Grouping, and Coding Amplitude-Modulated Pulses}}.
Master's thesis, Massachusetts Institute of Technology, 1949.
\bibitem{minimax}
P.~Gawrychowski and T.~Gagie.
\href{https://arxiv.org/abs/0812.2868}{Minimax trees in linear time}.
arXiv:0812.2868v2, 2009.
\bibitem{counter}
Math Discoveries.
\href{https://mathdiscoveries.org/results/arxiv-2009-02535-optimal-structures-node-computations}{Disproof of Construction 4 Optimality in Message-Passing Node Computations at $(13,4)$}.
Unrefereed preprint, edition 4, 21 December 2026.
\end{thebibliography}
\end{document}